\documentclass[11pt]{amsproc}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,array}
\usepackage{microtype,enumitem}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.05in]{geometry}
\allowdisplaybreaks[1]

\ifdefined\pdftexversion
  \DeclareMicrotypeSet*[protrusion]{maintext}{encoding={OT1,T1,TS1}}
  \DeclareMicrotypeSet*[expansion]{mainfonts}{encoding={OT1,T1,TS1},family={rm*,sf*}}
  \DeclareFontEncoding{QX}{}{}
  \DeclareFontSubstitution{QX}{lmr}{m}{n}
  \DeclareUnicodeCharacter{021B}{{\fontencoding{QX}\selectfont\symbol{181}}}
  \pdfglyphtounicode{tcommaaccent}{021B}
\fi

\usepackage[numbers]{natbib}

\usepackage[hidelinks]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{
  pdfauthor={Scott Duke Kominers},
  pdftitle={Completing the Kim--Kim--Oh Classification of Minimal-Rank
    n-Universal Lattices for 2 <= n <= 8}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{certificate}[theorem]{Certificate}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}

\title[Minimal-Rank $n$-Universal Lattices ($2\le n\le 8$)]%
  {Completing the Kim--Kim--Oh Classification of\\
   Minimal-Rank $n$-Universal Lattices for $2\le n\le 8$}

\author{Scott Duke Kominers}
\address{Harvard Business School; Department of Economics and Center of
  Mathematical Sciences and Applications, Harvard University; and
  a16z Frontier Research}
\email{kominers@fas.harvard.edu}


\date{November 20, 2026}

\thanks{I thank Aaron Tievsky, who introduced me to quadratic forms and the
  work of Kim, Kim, and Oh~\cite{KKO} more than twenty years ago. I appreciate
  comments at that time from Ellen Dickstein Kominers, Paul Kominers, William
  Kominers, Chris Mihelich, Antoni Rangachev, John Rickert, Jenny Sendova, Chris
  Skinner, Larry Washington, Susan Schwartz Wildstrom, and many others; and more
  recently from Glenn Bruda, Noam~D.~Elkies, Ben Golub, Vita Kala, Steven~J.\ 
  Miller, Joachim Neu, Byeong-Kweon Oh, Ken Ono, Igor Rapinchuk, Tim Roughgarden,
  and Jesse Shapiro. This work was conducted while I was visiting the
  Technological Innovation, Entrepreneurship, and Strategic Management (TIES) Group
  at the MIT Sloan School of Management; I greatly appreciate their hospitality.
  My earliest thinking about this problem was supported by a Research Science
  Institute summer scholarship.}

\begin{document}

\begin{abstract}
  A positive-definite integral lattice is \emph{$n$-universal} if it represents
  every positive-definite integral lattice of rank~$n$. We complete the
  classification of minimal-rank $n$-universal lattices for $2\le n\le 8$ by
  resolving the three cases left open by Kim, Kim, and Oh. We show that
  $I_3\perp A_1\perp A_2$ and $I_3\perp A_2\perp\langle 3\rangle$ are
  $3$-universal, whereas $I_6\perp A_2$ is \emph{not} $5$-universal.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{lattice} is a free $\Z$-module of finite rank with a positive-definite
symmetric bilinear form $(\ ,\ )$ taking values in $\Z$. In a basis
$e_1,\ldots,e_n$ of $\Lambda$, the \emph{Gram matrix} is $G=((e_i,e_j))$ and the
\emph{determinant} is $\det\Lambda=\det G$. Write $Q_F(z)=z^{\mathsf{T}}Fz$ for
any symmetric matrix $F$. The \emph{norm} $Q(u)=(u,u)$ equals $Q_G(z)$ for the
coordinate column $z$ of $u$.

We say that a lattice $L$ \emph{represents} a lattice $\Lambda$ if there exists
an isometric embedding $\Lambda\hookrightarrow L$ (not necessarily primitive).
We identify a lattice in a chosen basis with its Gram matrix. Thus $L$
represents $G$ precisely when $L$ contains vectors with Gram matrix $G$. A
lattice is \emph{$n$-universal} if it represents every lattice of rank $n$; it
then represents every lattice of rank $r<n$ because adjoining $n-r$ orthogonal
vectors of norm $1$ gives a lattice of rank $n$.

We write $\langle a_1,\ldots,a_n\rangle$ for the lattice with diagonal Gram
matrix $\operatorname{diag}(a_1,\ldots,a_n)$ and $\perp$ for orthogonal sum.
Thus $I_n=\langle 1,\ldots,1\rangle$ is $\Z^n$ with the usual dot product. We
use the \emph{root lattices} $A_n$, $E_6$, $E_7$, and $E_8$, normalized so that
their roots have norm $2$ (see \cite{SPLAG}). In particular, the lattice $A_n$
is the sublattice of $I_{n+1}$ comprising the vectors whose coordinates sum to
$0$.

Kim, Kim, and Oh \cite[Theorem~3]{KKO} recorded the least rank $u_{\Z}(n)$ of an
$n$-universal lattice for $n\le 10$. Synthesizing and building upon earlier work
\cite{Mordell,Ko1937,Earnest1994,KimOh1997,KKR,Oh} (see also
\cite{Schinzel,SchinzelNote}), they classified, up to isometry, all possible
minimal-rank $n$-universal lattices for $2\le n\le 8$.
The question of $n$-universality remained open for just three candidates,
indicated by stars in the following theorem.

\newpage 
\begin{theorem}[{Kim--Kim--Oh~\cite[Theorem~1 and Proposition~3]{KKO}}]
  \label{thm:kko}
  \leavevmode

  \begin{enumerate}
    \item
      There are exactly eleven $2$-universal $\Z$-lattices of rank $u_{\Z}(2)=5$
      up to isometry. They are:
      \begin{gather*}
        \langle 1,1,1,1,1\rangle,\quad
        \langle 1,1,1,1,2\rangle,\quad
        \langle 1,1,1,1,3\rangle,\quad
        \langle 1,1,1,2,2\rangle,\quad
        \langle 1,1,1,2,3\rangle,\\
        \langle 1,1,1\rangle \perp [2,1,2],\quad
        \langle 1,1,1\rangle \perp [2,1,3],\quad
        \langle 1,1,2\rangle \perp [2,1,2],\quad
        \langle 1,1,3\rangle \perp [2,1,2],\\
        \langle 1,1\rangle \perp [2,1,2,1,2],\quad
        \langle 1,1\rangle \perp [2,1,2,1,3],
      \end{gather*}
      where $[a,b,c]$ is shorthand for
      $\left(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\right)$ and
      $[a,b,c,d,e]$ is shorthand for
      $\left(\begin{smallmatrix}a&b&0\\b&c&d\\0&d&e\end{smallmatrix}\right)$.

    \item
      There are nine $3$-universal $\Z$-lattices of rank $u_{\Z}(3)=6$ found so
      far, and there can be at most two more [indicated by stars]. They are:
      \begin{gather*}
        I_6,\quad
        I_5 \perp A_1,\quad
        I_5 \perp \langle 3\rangle,\quad
        I_4 \perp A_1 \perp A_1,\quad
        I_4 \perp A_2,\quad
        I_4 \perp A_1\,10\!\left[1\;\tfrac{1}{2}\right], \\
        I_3 \perp A_3,\quad
        I_3 \perp A_2\,21\!\left[1\;\tfrac{1}{3}\right],\quad
        I_4 \perp A_1 \perp \langle 3\rangle,\quad
        I_3 \perp A_1 \perp A_2,^\star\quad
        I_3 \perp A_2 \perp \langle 3\rangle,^\star
      \end{gather*}
      where the brackets in this list indicate glue-vector parameters (see
      \cite{SPLAG}).

    \item
      There are exactly three $4$-universal $\Z$-lattices of rank $u_{\Z}(4)=7$.
      They are:
      \[
        I_7,\quad I_6 \perp A_1,\quad I_5 \perp A_2.
      \]

    \item
      There are two $5$-universal $\Z$-lattices of rank $u_{\Z}(5)=8$ found so
      far, and there can be at most one more [indicated by a star]. They
      are:
      \[
        I_8,\quad I_7 \perp A_1,\quad I_6 \perp A_2.^\star
      \]

    \item
      There are exactly two $6$-universal $\Z$-lattices of rank $u_{\Z}(6)=13$.
      They are:
      \[
        I_6 \perp E_7,\quad I_7 \perp E_6.
      \]

    \item
      There are exactly three $7$-universal $\Z$-lattices of rank
      $u_{\Z}(7)=15$. They are:
      \[
        I_7 \perp E_8,\quad
        I_8 \perp E_7,\quad
        I_7 \perp E_7\,6\!\left[1\;\tfrac{1}{2}\right].
      \]

    \item
      $I_8 \perp E_8$ is the only $8$-universal $\Z$-lattice of rank
      $u_{\Z}(8)=16$.
  \end{enumerate}
\end{theorem}

Each of the starred candidates is \emph{locally $n$-universal} \cite{KKO},
meaning that it represents all nonsingular integral lattices of rank $n$ over
$\Z_p$ for every prime $p$. But the genus of each candidate comprises multiple
isometry classes, so global universality does not immediately follow from local
universality.

\subsection*{Main result}

We resolve the three remaining cases in Theorem~\ref{thm:kko}.

\begin{theorem}
  \label{thm:main}
  \leavevmode
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.25em,nosep]
    \item
      $I_3\perp A_1\perp A_2$ is $3$-universal.
    \item
      $I_3\perp A_2\perp\langle 3\rangle$ is $3$-universal.
    \item
      $I_6\perp A_2$ is not $5$-universal.
  \end{enumerate}
\end{theorem}

Theorems~\ref{thm:kko} and~\ref{thm:main} together imply that there are exactly
eleven $3$-universal lattices of rank~$6$ and two $5$-universal lattices of
rank~$8$, up to isometry.

\subsection*{Strategy of the proof}

Let $L_6=I_3\perp A_1\perp A_2$ and $L_9=I_3\perp A_2\perp\langle 3\rangle$.
Kim, Kim, and Oh prove $2$-universality by prescribing one coordinate of an
embedding and representing the remaining binary form by a quaternary lattice of
class number~$1$ \cite[\S4]{KKO}. We use $L_6=K_3\perp\langle 2\rangle$ and
$L_9=K_9\perp\langle 1\rangle$, where the quinary lattice $K_j$ has determinant
$j$ and class number~$1$. In either case write $L=K_j\perp\Z v$ and put
$s=Q(v)$.

Every ternary lattice lies in a maximal integral overlattice, and an embedding
of the latter restricts to the original lattice. A ternary lattice containing a
vector of norm $1$ splits as $\langle 1\rangle\perp M$ with $M$ binary---and in
$L$ the orthogonal complement of a coordinate vector of $I_3$ is $2$-universal
by Theorem~\ref{thm:kko}(1). It therefore suffices to treat maximal ternary
lattices of minimum at least $2$.

Let $G$ be the Gram matrix of such a lattice. We choose the coefficients
$\lambda=(x,y,k)^{\mathsf{T}}$ along $v$ and seek vectors in $K_j$ with Gram
matrix $C=G-s\lambda\lambda^{\mathsf{T}}$. It suffices to make $C$ positive
definite and represented by $K_j$ over every $\Z_p$.

For $p=2,3$, we certify local representation of $C$ using three vectors in
$K_j\otimes\Z_p$ that are linearly independent modulo $p$ and whose Gram matrix
$F$ satisfies $Q_F\equiv Q_C$ coefficientwise modulo $8$ at $2$ or modulo $9$ at
$3$. We use classes of $(x,y,k)$ modulo $p$ for which every integral lift admits
three such vectors. Certificate~\ref{cert:progressions} chooses $x$ and
prescribes, at each prime, a congruence for $y$ and, once $y$ is fixed, a
congruence for $k$. Each congruence has modulus $p$ or $1$; the Chinese
remainder theorem then combines the congruences at $2$ and $3$ into an
arithmetic progression $y_0+h\Z$ for $y$ and, for each such $y$, an arithmetic
progression $k_0(y)+m\Z$ for $k$, with $h,m\mid 6$.

In a basis reduced as in Section~\ref{finite:geometry}, positive definiteness of
$C$ restricts $y$ to a real interval and, once $y$ is chosen, $k$ to another.
Taking $y\in y_0+h\Z$ and $k\in k_0(y)+m\Z$ ensures that $K_j$ represents $C$
over $\Z_2$ and $\Z_3$. If the intervals are sufficiently long, then we can
choose terms of these two arithmetic progressions for which $K_j\otimes\Z_p$
also represents $C$ at every prime $p\ge 5$. For any such maximal lattice that
could still fail to embed in $L$ over $\Z$, Certificate~\ref{cert:ranges} bounds
the first diagonal entry and the determinant of the leading $2\times2$ block of
the Gram matrix $G$ in a reduced basis; these bounds leave finitely many blocks
to consider.

Certificate~\ref{cert:finite} treats the remaining blocks. For most blocks it
gives a pair $(x,y)$ such that, for every maximal ternary lattice having that
block in a reduced basis, some $k$ makes $C$ positive definite and represented
by $K_j$ over every $\Z_p$. For the other blocks, bounds on $\det G$ in each
congruence class of the last column leave finitely many matrices $G$. For each,
the certificate records a $\lambda$ for which
$C_G(\lambda)=G-s\lambda\lambda^{\mathsf{T}}$ is positive definite and
represented by $K_j$ over every $\Z_p$.

Thus for each remaining reduced $G$ a single $\lambda$ gives a matrix $C$
represented by $K_j$ over $\R$ and every $\Z_p$. Since $K_j$ has class
number~$1$, it represents $C$ over $\Z$ as well, say by vectors $u_1,u_2,u_3$.
The vectors $u_i+\lambda_i v$ in $L$ then have Gram matrix $G$, as desired.
Together with the norm-$1$ case and restriction to sublattices, this proves
Theorem~\ref{thm:main}(i) and~(ii).

Section~\ref{sec:five} proves Theorem~\ref{thm:main}(iii) by exhibiting a
quinary lattice of determinant $117$ that does not embed in $I_6\perp A_2$. In a
putative embedding, the prescribed pairings force the first three basis images
to occupy four coordinates of $I_6$. The projections of the last two images onto
the remaining $I_2$ would then have nonsquare Gram determinant---contradicting
the identity $\det(X^{\mathsf{T}}X)=(\det X)^2$ for their $2\times2$ integer
coordinate matrix $X$.

\subsection*{Computational supplement and formalization}

The
\href{https://github.com/scduko/Kim-Kim-Oh-Classification/tree/v4/python}{Python supplement}
provides search programs and a separate exact-arithmetic checker for
Certificates~\ref{cert:progressions}--\ref{cert:finite}
(Appendix~\ref{app:verification}). The
\href{https://github.com/scduko/Kim-Kim-Oh-Classification/tree/v4/lean}{Lean~4 formalization}
proves all three assertions of Theorem~\ref{thm:main}, including verifying
the arithmetic inputs and finite computations in the $3$-universality proofs
(Appendix~\ref{app:lean}).

\section{The local embedding tests}
\label{sec:prelim}

Throughout Sections~\ref{sec:prelim}--\ref{sec:completion}, we fix
$L\in\{L_6,L_9\}$ and let $\Lambda$ denote the ternary lattice we seek to embed
in $L$. Write $L=K_j\perp\Z v$ with $s=Q(v)$. The index $j$ is the determinant
of the quinary summand $K_j$, and $js$ is the determinant of $L$. Explicitly,
\begin{equation}
  \label{eq:pairs}
  \begin{aligned}
    L_6 &= K_3 \perp \langle 2\rangle, &\qquad K_3 &= I_3 \perp A_2, \\
    L_9 &= K_9 \perp \langle 1\rangle, &       K_9 &= I_2 \perp A_2 \perp \langle 3\rangle.
  \end{aligned}
\end{equation}
For any lattice $N$, put $N_p=N\otimes_{\Z}\Z_p$. In particular
$K_{j,p}=(K_j)_p$. Write $\F_p=\Z/p\Z$. For $p$-adic entries, congruence modulo
$p^e$ means equality in $\Z_p/p^e\Z_p$.

An \emph{integral overlattice} of $\Lambda$ is a lattice in $\Lambda\otimes\Q$
containing $\Lambda$ with finite index and having integral pairings. A lattice
is \emph{maximal} if it has no proper integral overlattice. An overlattice of
index $d$ has determinant $\det\Lambda/d^2$, so every ternary lattice $\Lambda$
lies in a maximal integral overlattice, and an embedding of the latter restricts
to $\Lambda$.

Let $\Lambda$ be an arbitrary maximal ternary lattice. Fix a basis $e_1,e_2,e_3$
of $\Lambda$ and let $G$ be its Gram matrix in this basis. For a proposed
embedding $\Lambda\hookrightarrow L$, the coefficient along $v$ is a linear form
$\Lambda\to\Z$. Let $\lambda=(x,y,k)^{\mathsf{T}}$ be the column of its values
on the basis. The proposed images $e_i\mapsto u_i+\lambda_i v$ have Gram matrix
$G$ precisely when their components $u_i\in K_j$ have Gram matrix
\begin{equation}
  \label{eq:CGlambda}
  C=C_G(\lambda):=G-s\lambda\lambda^{\mathsf{T}}.
\end{equation}

The following lemma gives a sufficient condition for $L$ to represent $G$ in
terms of $C=C_G(\lambda)$ for a single $\lambda\in\Z^3$. Part~(a) is the
local--global step; it uses that $K_j$ has class number~$1$. Part~(b) makes the
local condition at primes $p\ge 5$ checkable over $\F_p$: there $K_{j,p}$ is
unimodular, and it suffices for the reduction of $Q_C$ to represent $j$. The
primes $p=2,3$ are handled by Lemma~\ref{lem:local-precision} below.

\begin{lemma}
  \label{lem:functional}
  Let $\lambda\in\Z^3$ and $C=C_G(\lambda)$ as in \eqref{eq:CGlambda}.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,nosep]
    \item
      If $C$ is positive definite and $K_{j,p}$ represents $C$ for every prime
      $p$, then $L$ represents $G$.
    \item
      Let $p\ge 5$. If $C\bmod p$ has rank at least~$2$, then $Q_C\bmod p$
      represents $j$ over $\F_p$. Whenever $Q_C\bmod p$ represents $j$, the
      lattice $K_{j,p}$ represents $C$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (a) The \emph{genus} of $K_j$ consists of the lattices $N$ with
  $N\otimes\R\cong K_j\otimes\R$ and $N_p\cong K_{j,p}$ for every prime $p$; its
  \emph{class number} is the number of isometry classes in the genus. In Nipp's
  tables of positive-definite quinary forms the discriminant is $16$ times the
  lattice determinant. The genera of $K_3$ and $K_9$ appear as genus~$8$ of
  discriminant~$48$ and genus~$21$ of discriminant~$144$, respectively; each
  contains only one isometry class \cite{Nipp} (see also
  \cite[Appendix~A.7]{LK}).

  Since $C$ is positive definite, $K_j\otimes\R$ represents $C$, and by
  hypothesis $K_{j,p}$ represents $C$ for every prime $p$. Hence some lattice in
  the genus of $K_j$ represents $C$ over $\Z$ \cite[Example~102:5]{OM} (see also
  \cite[Theorem~6.15 and Corollary~6.16]{SP}). As the class number is~$1$, that
  lattice is isometric to $K_j$, so there are $u_1,u_2,u_3\in K_j$ with Gram
  matrix $C$. Since $L=K_j\perp\Z v$ and $Q(v)=s$, the vectors
  $u_i+\lambda_i v\in L$ have Gram matrix $C+s\lambda\lambda^{\mathsf{T}}=G$.

  (b) Since $p\ge 5$ and $j\in\{3,9\}$, $j$ is a unit in $\Z_p$, so $K_{j,p}$ is
  \emph{unimodular}, i.e., its determinant is a unit. Let $H$ be the hyperbolic
  plane, with Gram matrix
  $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. It represents
  every $d\in\Z_p$, since $(1,d/2)$ has norm $d$.

  \emph{Structure of $K_{j,p}$.} For odd $p$, a unimodular $\Z_p$-lattice of
  rank at least~$3$ splits off a copy of $H$ \cite[Theorem~5.26]{SP}. Applying
  this twice to the rank-$5$ lattice $K_{j,p}$ gives
  $K_{j,p}\cong H\perp H\perp\langle\varepsilon\rangle$. Comparing determinants,
  with $\det H=-1$, gives $\varepsilon=ju^2$ for some $u\in\Z_p^\times$, so
  $\langle\varepsilon\rangle$ contains a vector of norm $j$.

  \emph{Structure of $C$.} Choose $z\in\Z_p^3$ with $Q_C(z)\equiv j\pmod{p}$.
  Then $Q_C(z)/j\in1+p\Z_p$ is a square in $\Z_p^\times$, and rescaling $z$
  gives $Q_C(z)=j$. Because $j$ is a unit, the projection
  $w\mapsto w-\tfrac{w^{\mathsf{T}}Cz}{j}z$ is integral, so $M=(\Z_p^3,C)$
  splits as $\Z_pz\perp M'$ with $M'$ binary. As $p$ is odd, $M'$ has an
  orthogonal basis $f_1,f_2$, of norms $d_1,d_2$, say.

  \emph{The embedding.} Send $z$ to a vector of norm $j$ in
  $\langle\varepsilon\rangle$, and send $f_i$ to $(1,d_i/2)$ in the $i$-th copy
  of $H$. The images are pairwise orthogonal of norms $j,d_1,d_2$, so this is an
  isometric embedding of $M$ into $K_{j,p}$.

  Finally, if $C\bmod p$ has rank at least~$2$, then $Q_C\bmod p$ contains a
  nonsingular binary subform, which represents every nonzero element of $\F_p$
  \cite[Corollary~2.8]{SP} (also \cite[\S1.3]{Kitaoka}); in particular it
  represents $j\not\equiv 0\pmod{p}$.
\end{proof}

Call $\Lambda$ \emph{maximal at $p$} if $\Lambda_p$ has no proper integral
$\Z_p$-overlattice. To check maximality over $\Z$, it suffices to exclude
overlattices of prime index. Over $\Z$ or $\Z_p$, an overlattice of index $p$ is
generated by adjoining $z/p$ in basis coordinates, where
$z\not\equiv 0\pmod{p}$. The pairings with the basis vectors and the norm of
$z/p$ are integral precisely when
\begin{equation}
  \label{eq:maximal}
  Gz \equiv 0 \pmod{p},\qquad
  Q_G(z) \equiv 0 \pmod{p^2}.
\end{equation}
Once the first congruence holds, the second depends only on $z\bmod p$. An
integer representative of a nonzero $p$-adic solution modulo $p$ therefore
satisfies both congruences. Thus maximality over $\Z$ is equivalent to
maximality at every $p$. For odd $p$, maximality implies
$G\not\equiv 0\pmod{p}$. Otherwise $(G/p)\bmod p$ has a nonzero vector of norm
$0$. If the form is singular, take a nonzero vector in its radical. In a
nonsingular diagonal form, the leading binary form represents the negative of
the third diagonal entry over $\F_p$. In either case an integral lift satisfies
\eqref{eq:maximal}.

At $2$, an integral overlattice of index $2$ implies $4\mid\det G$. Conversely,
suppose $4\mid\det G$. On $\ker(G\bmod 2)$, the map $z\mapsto Q_G(z)/2\bmod 2$
is independent of the lift by \eqref{eq:maximal} and linear, since
$z^{\mathsf{T}}Gw$ is even there. If the kernel of $G\bmod 2$ has dimension at
least $2$, this linear form vanishes on a nonzero vector. If it has dimension
$1$, lift a generator to $z$ and take it last in a $\Z_2$-basis. Modulo $2$ the
first two vectors span a complement to the radical, so their Gram determinant is
odd. Their pairings with $z$ are even. The full determinant is therefore
congruent modulo $4$ to that odd determinant times $Q_G(z)$, giving
$4\mid Q_G(z)$. In both cases a nonzero class satisfies \eqref{eq:maximal}. This
proves that maximality over $\Z_2$ is equivalent to $4\nmid\det G$.

Table~\ref{tab:local-targets} gives diagonal Gram matrices for $K_{j,p}$ at
$p=2,3$. Let $\alpha_1,\alpha_2$ be simple roots of $A_2$, with
$(\alpha_1,\alpha_2)=-1$. The orthogonal vectors $\alpha_1,\alpha_1+2\alpha_2$
have norms $2,6$ and span a sublattice of index $2$. They form a basis over
$\Z_3$. If $e$ has norm $1$ and is orthogonal to $A_2$,
$e+\alpha_1,e+\alpha_2,e-\alpha_1-\alpha_2$ are orthogonal of norm $3$. They
span a sublattice of index $3$ in $\Z e\perp A_2$, hence form a basis over
$\Z_2$.

\begin{table}[htbp]
  \centering
  \caption{Diagonal Gram matrices of $K_{3,p}$ and $K_{9,p}$ for $p=2,3$}
  \label{tab:local-targets}
  \begin{tabular}{c|cc}
    $p$ & $K_{3,p}$ & $K_{9,p}$ \\
    \hline
    $2$ & $\operatorname{diag}(1,1,3,3,3)$ & $\operatorname{diag}(1,3,3,3,3)$ \\
    $3$ & $\operatorname{diag}(1,1,1,2,6)$ & $\operatorname{diag}(1,1,2,3,6)$
  \end{tabular}
\end{table}

For $p=2,3$ and a symmetric $3\times3$ matrix $F$ over $\Z_p$, let $[F]_p$
denote its congruence class in the given basis. At $2$ we reduce the diagonal
entries modulo $8$ and the off-diagonal entries modulo $4$. At $3$ we reduce
every entry modulo $9$. Thus equality of two such classes means coefficientwise
equality of the quadratic forms modulo $8$ or $9$, respectively. Since
\eqref{eq:maximal} depends only on $[G]_p$, the class $[G]_p$ determines whether
the lattice is maximal at $p$.

We say that $N$ \emph{primitively represents} $M$ if there exists an isometric
embedding $\iota:M\hookrightarrow N$ for which $N/\iota(M)$ is torsion-free.

\begin{lemma}
  \label{lem:local-precision}
  Let $p=2$ or $3$, and let $J$ be the Gram matrix of $K_{j,p}$ in
  Table~\ref{tab:local-targets}. If $X$ is a $5\times3$ matrix over $\Z_p$ of
  rank $3$ modulo $p$ and $[X^{\mathsf{T}}JX]_p=[C]_p$, then $K_{j,p}$
  primitively represents $C$.
\end{lemma}
\begin{proof}
  Extend the columns of $X$ to a basis of $\Z_p^5$ and replace the leading Gram
  block $X^{\mathsf{T}}JX$ in this basis by $C$. In the original basis write the
  modified Gram matrix as $J+E$, so that $X^{\mathsf{T}}(J+E)X=C$. In the
  extended basis the coefficients of the change in the quadratic form belong to
  $8\Z_2$ or $9\Z_3$, respectively. This divisibility is preserved on returning
  to the original basis. Thus at $2$ the diagonal entries of $E$ belong to
  $8\Z_2$ and the off-diagonal entries to $4\Z_2$. At $3$ all entries of $E$
  belong to $9\Z_3$.

  Starting with $M=J+E$ in the original basis, we orthogonalize in the diagonal
  order of $J$. At step $i$, keep the original indices on the remaining block
  $M$, put $d=M_{ii}$, and subtract $M_{i\ell}/d$ times basis vector $i$ from
  each vector $\ell>i$. This changes $M_{k\ell}$ for $k,\ell>i$ by
  $-M_{ki}M_{i\ell}/d$. At $2$, $d$ is odd and this correction belongs to
  $16\Z_2$. At $3$, $d\equiv J_{ii}\pmod{9}$ has valuation at most $1$ and the
  correction belongs to $27\Z_3$. In each case the basis change is integral and
  preserves the congruences on the remaining block.

  The ratio of the $i$-th diagonal entry to $J_{ii}$ lies in $1+8\Z_2$ or
  $1+3\Z_3$, respectively, so it equals $u_i^2$ for some $u_i\in\Z_p^\times$.
  Multiplying the $i$-th orthogonal basis vector by $u_i^{-1}$ gives a basis
  with Gram matrix $J$. Thus the combined change of basis
  $P\in\mathrm{GL}_5(\Z_p)$ satisfies $P^{\mathsf{T}}(J+E)P=J$.

  In the basis with Gram matrix $J$, the original three columns have coordinates
  $Y=P^{-1}X$. Hence $Y^{\mathsf{T}}JY=X^{\mathsf{T}}(J+E)X=C$. Moreover,
  $P^{-1}$ takes a $\Z_p$-basis extending the columns of $X$ to one extending
  the columns of $Y$. Thus $Y$ gives a primitive embedding of the lattice with
  Gram matrix $C$ into $K_{j,p}$.
\end{proof}

Let $\mathcal{R}_{j,p}$ consist of the classes $[X^{\mathsf{T}}JX]_p$ as $X$
ranges over $5\times3$ matrices over $\Z_p$ of rank $3$ modulo $p$. By
Lemma~\ref{lem:local-precision}, $[C]_p\in\mathcal{R}_{j,p}$ certifies that
$K_{j,p}$ primitively represents $C$. We compute $\mathcal{R}_{j,p}$ in Python
by enumerating the possible residues of each row of $X$ in turn, as described in
Appendix~\ref{app:correction-tests}.

\section{Reduced bases and primes dividing the binary determinant}
\label{finite:geometry}

We take a Hermite--Korkine--Zolotarev reduced basis $e_1,e_2,e_3$ of $\Lambda$
\cite[Definition~16]{Nguyen} and write its Gram matrix as
\[
  G =
  \begin{pmatrix}
    a   & b   & r_1 \\
    b   & c   & r_2 \\
    r_1 & r_2 & f
  \end{pmatrix}
  =
  \begin{pmatrix}
    B             & r \\
    r^{\mathsf{T}} & f
  \end{pmatrix},
  \qquad \delta = \det B = ac-b^2, \quad D = \det G.
\]
The Gram--Schmidt vectors of this basis have squared lengths $a$,
$\beta=\delta/a$, and $\gamma=D/\delta$, respectively. By size reduction and a
choice of signs for $e_2,e_3$,
\[
  0\le 2b\le a,\qquad 0\le 2r_1\le a,\qquad
  2|ar_2-br_1|\le\delta.
\]
Since $e_1$ is shortest, $a\le\min(c,f)$ and $\beta=c-b^2/a\ge c-a/4\ge 3c/4$.
In the lattice projected onto $e_1^\perp$, the projection of $e_2$ is shortest
among nonzero vectors. Comparing it with the projection of $e_3$ gives
\[
  \beta\le f-r_1^2/a
    =\gamma+\beta\left(\frac{ar_2-br_1}{\delta}\right)^2
    \le\gamma+\beta/4.
\]
Thus we have
\begin{equation}
  \label{eq:lengths}
  a\le c\le 4\beta/3,\qquad \gamma\ge 3\beta/4.
\end{equation}
Write $\lambda=(x,y,k)^{\mathsf{T}}$ for the coefficients of the linear form in
this basis and put $\alpha=(x,y)^{\mathsf{T}}$ and
$\mu=\alpha^{\mathsf{T}}B^{-1}r$. Positive definiteness of
$C=G-s\lambda\lambda^{\mathsf{T}}$ is equivalent to
$s\lambda^{\mathsf{T}}G^{-1}\lambda<1$. Completing squares gives
\begin{equation}
  \label{eq:highcost}
  s\lambda^{\mathsf{T}}G^{-1}\lambda
  =s\left(\frac{x^2}{a}+\frac{(y-bx/a)^2}{\beta}
             +\frac{(k-\mu)^2}{\gamma}\right).
\end{equation}

For fixed $x,y$, the leading block $B'=B-s\alpha\alpha^{\mathsf{T}}$ has
determinant $\Delta=\delta(1-s\alpha^{\mathsf{T}}B^{-1}\alpha)$. Thus $B'$ is
positive definite (written $B'>0$) precisely when $\Delta>0$. The determinant of
the full matrix is
\[
  \det C=\frac{D\Delta}{\delta}
        -s\delta\bigl(k-\mu\bigr)^2.
\]
By Sylvester's criterion \cite[Theorem~7.2.5(b)]{HornJohnson}, $C$ is positive
definite precisely when $B'>0$ and $\det C>0$. When $\Delta>0$, the formula for
$\det C$ shows that $\det C>0$ precisely when $k$ lies in the open interval
\[
  I(\alpha)=(\mu-\theta,\ \mu+\theta),\qquad
  \theta=\sqrt{\frac{D\Delta}{s\delta^2}}=\sqrt{\frac{\gamma\Delta}{s\delta}}.
\]
This yields an upper bound on $D$ when $L$ fails to represent $\Lambda$. Fix
$\alpha$ with $\Delta>0$ and an arithmetic progression $k_0+m\Z$ with $k_0\in\Z$
and $m\in\Z_{>0}$, and suppose there is an integer $g\ge 1$ such that any $g$
consecutive terms of the progression include a $k$ for which $K_{j,p}$
represents $C_G((x,y,k)^{\mathsf{T}})$ at every prime $p$. If $\theta>mg/2$,
then $I(\alpha)$ contains a closed interval of length $mg$, hence $g$
consecutive terms of $k_0+m\Z$, hence such a $k$. For this $k$ the matrix $C$ is
positive definite, and Lemma~\ref{lem:functional}(a) shows that $L$ represents
$G$. Consequently, if $L$ fails to represent $\Lambda$, then $\theta\le mg/2$,
that is, $\gamma\le s\delta(mg)^2/(4\Delta)$. Since $D=\delta\gamma$, we have
\begin{equation}
  \label{eq:sectionbound}
  D\le\frac{s\delta^2(mg)^2}{4\Delta}
\end{equation}
for every such choice of $\alpha$, $k_0+m\Z$, and $g$.

\begin{lemma}
  \label{lem:scalar-slice}
  Fix $p\ge 5$ with $G\not\equiv 0\pmod{p}$, and fix
  $\alpha=(x,y)^{\mathsf{T}}$. If $p\nmid\Delta$, then $C$ has rank at least $2$
  modulo $p$ for every $k$. If $p\mid\Delta$ and $(B,\alpha)\ne(0,0)\bmod p$,
  the integers $k$ for which $C\bmod p$ has rank at most $1$ lie in at most two
  residue classes modulo $p$. At most one such class occurs if, in addition,
  $p\nmid\delta$, $B\equiv 0\bmod p$, or $B'\equiv 0\bmod p$.
\end{lemma}
\begin{proof}
  We work over $\F_p$. If $B'$ is nonsingular, then it already gives rank at
  least $2$. Now suppose $B'$ is singular and $(B,\alpha)\ne(0,0)$. For
  $z\in\F_p^2$ put $\alpha(z)=\alpha^{\mathsf{T}}z$ and $r(z)=r^{\mathsf{T}}z$.
  If $C$ has rank at most $1$, then the Gram determinant of
  $(z_1,z_2,0)^{\mathsf{T}}$ and $(0,0,1)^{\mathsf{T}}$ for the form $C\bmod p$
  vanishes. Thus
  \[
    (Q_B(z)-s\alpha(z)^2)(f-sk^2)-(r(z)-sk\alpha(z))^2=0.
  \]
  For $B\ne0$ choose $z$ with $Q_B(z)\ne0$. The coefficient of $k^2$ is
  $-sQ_B(z)\ne0$, giving at most two roots. For $B=0$ we have $\alpha\ne0$. If
  $r\ne0$, choose $z$ outside the union of $\ker\alpha$ and $\ker r$, which has
  at most $2p-1<p^2$ elements. The equation is then linear with nonzero
  coefficient $2s\alpha(z)r(z)$. If $r=0$, then $f\ne0$ and any $z$ with
  $\alpha(z)\ne0$ makes the left side nonzero.

  Finally, for $z\in\ker B'$ the equation reduces to $r(z)=sk\alpha(z)$. If $B$
  is nonsingular, every nonzero $z\in\ker B'$ has $\alpha(z)\ne0$ because
  $B=B'+s\alpha\alpha^{\mathsf{T}}$. If $B'=0$, then $\alpha\ne0$ and we may
  again choose $z$ with $\alpha(z)\ne0$. In either case the equation determines
  $k$ uniquely in $\F_p$ whenever $C\bmod p$ has rank at most $1$.
\end{proof}

\section{Proof of \texorpdfstring{$3$}{3}-universality}
\label{sec:completion}

\subsection{A uniform bound for the leading binary block}
\label{sec:high}

Since every ternary lattice lies in a maximal integral overlattice
(Section~\ref{sec:prelim}), it suffices to show that $L$ represents every
maximal ternary lattice $\Lambda$. If $\Lambda$ contains a vector $e$ of norm
$1$, then $\Lambda=\Z e\perp M$ for a binary lattice $M$. The orthogonal
complement of a coordinate vector of $I_3$ is $\langle 1,1,2\rangle\perp A_2$ in
$L_6$ and $\langle 1,1,3\rangle\perp A_2$ in $L_9$. Both complements represent
every binary lattice by Theorem~\ref{thm:kko}(1), since $[2,1,2]\simeq A_2$.
Sending $e$ to the coordinate vector and embedding $M$ in its complement shows
that $L$ represents $\Lambda$. Thus any maximal ternary lattice that $L$ fails
to represent has \emph{minimum} (least nonzero norm) at least $2$. We call such
a non-represented lattice an \emph{exception} for $L$.

We may therefore take $\Lambda$ to have minimum $a\ge 2$. In a
Hermite--Korkine--Zolotarev reduced basis with the signs chosen as in
Section~\ref{finite:geometry}, its Gram matrix $G$ has $G_{11}=a$. Prescribing
$\lambda=(x,y,k)^{\mathsf{T}}$ fixes the coefficients of the three basis images
along $v$. Their components in $K_j$ must then have Gram matrix
$C_G(\lambda)=G-s\lambda\lambda^{\mathsf{T}}$.

For $p=2,3$, we check whether $[C_G(\lambda)]_p\in\mathcal{R}_{j,p}$. Membership
means that three vectors of $K_{j,p}$, linearly independent modulo $p$, have a
Gram matrix $F$ satisfying the following congruences:
\begin{itemize}
  \item
    At $2$, the diagonal entries of $F$ and $C_G(\lambda)$ agree modulo $8$ and
    the off-diagonal entries agree modulo $4$.
  \item
    At $3$, all corresponding entries agree modulo $9$.
\end{itemize}
These are the coefficientwise congruences of the norm polynomials modulo $8$ and
$9$, respectively, since each mixed coefficient is twice the corresponding Gram
entry. Lemma~\ref{lem:local-precision} then gives a primitive representation of
$C_G(\lambda)$ over $\Z_p$ by $K_{j,p}$.

Different integral lifts of a coefficient class $\bar\lambda\in\F_p^3$ can give
different Gram classes $[C_G(\lambda)]_p$. To ensure primitive representation
for every lift, we use the following set for $\sigma=[G]_p$.
\[
  \mathcal{U}_{j,p}(\sigma)=\left\{\bar\lambda\in\F_p^3:
  [C_G(\lambda)]_p\in\mathcal{R}_{j,p}
  \text{ for every integral lift }\lambda\text{ of }\bar\lambda\right\}.
\]
For example, take $L=L_9$, $G=\operatorname{diag}(2,3,5)$ and $x=1$. Then
$(1,y,k)^{\mathsf{T}}\bmod 2$ belongs to $\mathcal{U}_{9,2}([G]_2)$ exactly when
$k\equiv 1-y\pmod{2}$, and $(1,y,k)^{\mathsf{T}}\bmod 3$ belongs to
$\mathcal{U}_{9,3}([G]_3)$ for every $y,k$. We may therefore take any $y\in\Z$
and then any $k\in1-y+2\Z$. The arithmetic progressions for $y$ and $k$ have
common differences $1$ and $2$, respectively.

For $p=2,3$, let $\sigma_p$ range over the classes $[G]_p$ of maximal ternary
$\Z_p$-lattices. Fix $(\sigma_2,\sigma_3)$ and $x\in\{0,1,2,3,6\}$. At each
prime $p$, we use $\mathcal{U}_{j,p}(\sigma_p)$ to compute congruences for $y$
and, once $y$ is fixed, for $k$ (Appendix~\ref{app:prescriptions}). Their moduli
$h_p$ and $m_p$ each belong to $\{1,p\}$. The Chinese remainder theorem combines
the congruences at $2$ and $3$, giving $h=h_2h_3$ and $m=m_2m_3$. For each
resulting triple $(x,h,m)$ there is an arithmetic progression $y_0+h\Z$ for $y$
and, for each $y$ in it, an arithmetic progression $k_0(y)+m\Z$ for $k$ such
that
\begin{equation}
  \label{eq:choices-23}
  (x,y,k)^{\mathsf{T}}\bmod p\in\mathcal{U}_{j,p}(\sigma_p)
  \qquad(p=2,3)
\end{equation}
for every $k\in k_0(y)+m\Z$.

We impose two further restrictions on the triples $(x,h,m)$. First, we require
$sx^2<a$, so the entry $a-sx^2$ of $C$ is positive, which is necessary for $C$
to be positive definite. Second, suppose $x=0$, so that
$\alpha=(0,y)^{\mathsf{T}}$. The argument below needs
$\alpha\not\equiv 0\pmod{p}$ for every prime $p\ge 5$, and it is convenient to
have $|y|\le 6$. We therefore take $y$ to be a \emph{signed divisor of $6$},
i.e., $y\in\{\pm1,\pm2,\pm3,\pm6\}$. At primes $p\ge 5$ dividing $a$ but not
$c$, we need to control the entry $c-sy^2$ of $B'$. The certificate must choose
$h$ uniformly in the second diagonal entry $c$. We say that $h$
\emph{satisfies the signed-divisor condition (for $L$ and $a$)} if, for every
integer $c_*$ and every $y_0\in\Z$, there is a signed divisor $y$ of $6$ with
$y\equiv y_0\pmod{h}$ such that, for every prime $p\ge 5$ with $p\mid a$ and
$p\nmid c_*$,
\[
  c_*-sy^2\equiv 0\pmod{p}
  \qquad\text{or}\qquad
  c_*-sy^2\bmod p\in j(\F_p^\times)^2.
\]
Here $j(\F_p^\times)^2$ is the \emph{square class} of $j$ in $\F_p^\times$. The
condition depends on $c_*$ only modulo the product of the primes $p\ge 5$
dividing $a$, so it is a finite check. When $x=0$, we require that $h$ satisfy
this condition and that $a\le 72$. For $a\ge 73$, only $x>0$ is allowed, and
$sx^2\le 72<a$ for every such choice. Thus for $a\ge 73$ the eligible pairs
$(\sigma_2,\sigma_3)$ and the triples available to each pair depend on $a$ only
through $a\bmod 12$ (Appendix~\ref{app:prescriptions}).

We state the outcomes of the finite computations as \emph{certificates}.
Appendix~\ref{app:verification} describes how the accompanying Python programs
check them, and Appendix~\ref{app:lean} describes their verification in Lean.

\begin{certificate}[Local choices]
  \label{cert:progressions}
  Fix $L\in\{L_6,L_9\}$ and an integer $a\ge 2$, the prescribed first diagonal
  entry $G_{11}=Q(e_1)$ in the reduced basis of Section~\ref{finite:geometry}.
  For $p=2,3$, let $\sigma_p$ be the Gram class of a maximal ternary
  $\Z_p$-lattice. Assume that the first diagonal entries of $\sigma_2$ and
  $\sigma_3$ are congruent to $a$ modulo $4$ and $3$, respectively. For each
  such pair $(\sigma_2,\sigma_3)$ there are $x\in\{0,1,2,3,6\}$ and positive
  divisors $h,m$ of $6$ with the following property:
  \begin{quote}
    There is an arithmetic progression $y_0+h\Z$ such that, for each $y$ in it,
    \eqref{eq:choices-23} holds for every $k$ in an arithmetic progression
    $k_0(y)+m\Z$.
  \end{quote}
  \noindent Moreover, $sx^2<a$ and, if $x=0$, then $a\le 72$ and $h$ satisfies
  the signed-divisor condition.
\end{certificate}
For every maximal ternary lattice with Gram matrix $G$ and $G_{11}=a$, the pair
$([G]_2,[G]_3)$ satisfies these congruences. Other pairs may satisfy them as
well.

\emph{Choosing $y$.} Fix a triple $(x,h,m)$ for $([G]_2,[G]_3)$ from
Certificate~\ref{cert:progressions}. We seek $y\in y_0+h\Z$ near $bx/a$ to keep
the second term of \eqref{eq:highcost} small enough for the leading block $B'$
to be positive definite. The choice of $y$ must also ensure that, at each prime
$p\ge 5$ dividing $\det B'$, the form $C\bmod p$ represents $j$ for all $k$
outside at most one residue class modulo $p$.

Let $q_1<q_2<\cdots$ be the primes at least $5$, put $P_t=q_1\cdots q_t$ with
$P_0=1$, and choose $t$ by $P_t\le\delta<P_{t+1}$. Every positive integer at
most $\delta$ has at most $t$ distinct prime divisors at least $5$. The
\emph{gap bound} $g_t$ of Appendix~\ref{app:prescriptions} applies to both
arithmetic progressions $y_0+h\Z$ and $k_0(y)+m\Z$. Given one forbidden residue
class modulo each of at most $t$ primes $p\ge 5$, any $g_t$ consecutive terms of
either arithmetic progression contain a term avoiding all the forbidden classes,
since $h,m\mid 6$.

To see when a prime $p\ge 5$ dividing $\delta=\det B$ can also divide
$\Delta=\det B'$, use the identity
\begin{equation}
  \label{eq:shared-prime}
  a\Delta=(a-sx^2)\delta-s(ay-bx)^2.
\end{equation}
For $x>0$ and each $p\ge 5$ dividing $\delta$ but not $a$, exclude
$y\equiv bxa^{-1}\pmod{p}$. This makes $p\nmid\Delta$. Since $h\mid 6$, one of
the $g_t$ terms of $y_0+h\Z$ nearest $bx/a$ avoids all these classes. For $x=0$
apply the signed-divisor condition with $c_*=c$ to choose $y$ in $y_0+h\Z$. Thus
$|y-bx/a|\le w/2$, where $w=hg_t$ for $x>0$ and $w=12$ for $x=0$.

\emph{Choosing $k$.} With $x,y$ fixed, every $k\in k_0(y)+m\Z$ gives a matrix
$C$ primitively represented by $K_{j,2}$ and $K_{j,3}$, by \eqref{eq:choices-23}
and Lemma~\ref{lem:local-precision}. We seek a $k$ in this progression for which
$C$ is positive definite and $C\bmod p$ represents $j$ at every prime $p\ge 5$.
Once $B'>0$, positive definiteness restricts $k$ to the interval $I(\alpha)$ of
Section~\ref{finite:geometry}, centered at $\mu$. Such a $k$ exists whenever
\begin{equation}
  \label{eq:scalar-cost}
  \beta>\frac{s}{1-sx^2/a}
      \left(\frac{w^2}{4}+\frac{m^2g_t^2}{3}\right).
\end{equation}
Since $|y-bx/a|\le w/2$, the first two terms in parentheses in
\eqref{eq:highcost} sum to less than $1/s$. Hence $B'>0$ and
$0<\Delta\le\delta$. For $p\ge 5$ with $p\nmid\Delta$, the nonsingular block
$B'\bmod p$ already represents $j$. For each $p\ge 5$ dividing $\Delta$, we
shall exclude at most one residue class modulo $p$ from the choice of $k$; for
every integer $k$ outside that class, if any, $C\bmod p$ represents $j$ over
$\F_p$.

One of $x,y$ is a signed divisor of $6$, so $\alpha\not\equiv 0\pmod{p}$. If
$p\nmid\delta$, Lemma~\ref{lem:scalar-slice} shows that $C\bmod p$ has rank at
least $2$ outside at most one residue class modulo $p$, and
Lemma~\ref{lem:functional}(b) gives representation of $j$.

If $p$ divides both $\delta$ and $\Delta$, then \eqref{eq:shared-prime} gives
$ay\equiv bx\pmod{p}$. For $x>0$ the choice of $y$ forces $p\mid a$. For $x=0$
the same follows since $p\nmid y$. Then $p\mid b$ and
$\Delta\equiv-sx^2c\pmod{p}$. For $x>0$ this forces $p\mid c$. Whenever
$p\mid c$, we have $B\equiv 0\pmod{p}$, so Lemma~\ref{lem:scalar-slice} gives
rank at least $2$ for $C\bmod p$ except possibly when $k$ lies in a single
residue class modulo $p$.

It remains to consider $x=0$ and $p\nmid c$. Here
$B'\equiv\operatorname{diag}(0,c-sy^2)\pmod{p}$. Since $p\mid a$ and $p\nmid c$,
the signed-divisor condition with $c_*=c$ gives two possibilities for $c-sy^2$
modulo $p$. If $c-sy^2\equiv 0\pmod{p}$, then $B'\equiv 0\pmod{p}$ and
Lemma~\ref{lem:scalar-slice} gives $\operatorname{rank}(C\bmod p)\ge 2$ for all
$k$ outside at most one residue class modulo $p$. Otherwise $c-sy^2=ju^2$ in
$\F_p$ for some $u\in\F_p^\times$. For every $k$, the vector
$(0,u^{-1},0)^{\mathsf{T}}$ then has norm $j$ for $C\bmod p$, so no residue
class is excluded.

Since $0<\Delta\le\delta$, at most $t$ primes $p\ge 5$ divide $\Delta$. Among
the $g_t$ terms of $k_0(y)+m\Z$ nearest $\mu$, the gap bound gives a $k$ outside
every excluded class. Thus $C\bmod p$ represents $j$ at every $p\ge 5$.
Moreover, $|k-\mu|\le mg_t/2$. Using $\gamma\ge 3\beta/4$, we obtain
$s(k-\mu)^2/\gamma\le sm^2g_t^2/(3\beta)$. Together with $|y-bx/a|\le w/2$,
inequality~\eqref{eq:scalar-cost} now gives
$s\lambda^{\mathsf{T}}G^{-1}\lambda<1$ in \eqref{eq:highcost}. Thus $C$ is
positive definite. Lemma~\ref{lem:functional}(b) gives representation of $C$ by
$K_{j,p}$ at every $p\ge 5$, and \eqref{eq:choices-23} gives it at $2$ and $3$.
Lemma~\ref{lem:functional}(a) now gives an embedding $\Lambda\hookrightarrow L$.

Fix $L$, $a$, and $t$. For each pair $(\sigma_2,\sigma_3)$ in
Certificate~\ref{cert:progressions}, minimize the right-hand side of
\eqref{eq:scalar-cost} over its valid triples. The certificate supplies at least
one, so the minimum is finite. Let $H_j(a,t)$ be the largest of these minima. An
exception satisfies $3a/4\le\beta=\delta/a\le H_j(a,t)$ by \eqref{eq:lengths}.
Hence $H_j(a,t)^2\ge 3\delta/4\ge 3P_t/4$. The estimate in
Appendix~\ref{app:prescriptions} rules this out for $t\ge 27$. For $t<27$ we
compute the endpoints of the determinant intervals in the following certificate.

\begin{certificate}[Determinant ranges]
  \label{cert:ranges}
  For $a\ge 2$ and $0\le t<27$, the interval
  \[
    \max(P_t,3a^2/4)\le\delta\le\min(P_{t+1}-1,aH_j(a,t))
  \]
  contains an integer for 536 pairs $(a,t)$ for $L_6$ and 1,136 for $L_9$. The
  largest $a$ values in the respective lists of pairs are $494$ and $855$.
\end{certificate}

\subsection{The remaining binary blocks}
\label{sec:finite}

For the fixed $L$, write
\[
  \mathcal{B}_j=\bigcup_{(a,t)}\mathcal{B}_j(a,t),
\]
where $(a,t)$ ranges over the pairs in Certificate~\ref{cert:ranges} and
$\mathcal{B}_j(a,t)$ comprises the integral matrices
$B=\left(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\right)$ with
\[
  0\le 2b\le a,\qquad c\ge a,\qquad
  \delta=ac-b^2 \text{ in the corresponding determinant interval}.
\]
To enumerate $\mathcal{B}_j(a,t)$, we take each integer $\delta$ in the interval
and each $b$ with $0\le 2b\le a$, and keep $c=(\delta+b^2)/a$ when it is an
integer with $c\ge a$.

Every exception has its leading block in $\mathcal{B}_j$: in the reduced basis
of Section~\ref{finite:geometry} we have $0\le 2b\le a\le c$, and
Section~\ref{sec:high} places $\delta$ in the determinant interval for
$a=G_{11}$ and the $t$ with $P_t\le\delta<P_{t+1}$.

Fix $B\in\mathcal{B}_j$ and let $t$ be the unique index with
$P_t\le\det B<P_{t+1}$. Write
\[
  [B]_2=(a\bmod 8,b\bmod 4,c\bmod 8),\qquad [B]_3=B\bmod 9.
\]
In the maximum defining $H_j(a,t)$, we restrict to pairs of maximal Gram classes
$(\sigma_2,\sigma_3)$ with leading blocks $[B]_2,[B]_3$, respectively. If there
is no such pair, then $B$ cannot occur in a maximal ternary lattice. Otherwise
let $H_j(B,t)$ be the restricted maximum, so $H_j(B,t)\le H_j(a,t)$. We define
$\mathcal{B}_j^{\circ}\subseteq \mathcal{B}_j$ to include $B$ precisely when
$H_j(B,t)$ is defined and $\det B\le aH_j(B,t)$. Every exception has its leading
block in $\mathcal{B}_j^{\circ}$ by the argument in Section~\ref{sec:high},
since its pair $([G]_2,[G]_3)$ is among those in the restricted maximum.
Enumerating $\mathcal{B}_j$ and retaining the blocks in $\mathcal{B}_j^{\circ}$
gives 534,827 blocks for $L_6$ and 8,521,181 for $L_9$
(Appendix~\ref{app:bounded}, Table~\ref{tab:enumeration}, first row).

\emph{Representing every maximal completion with one pair.} Fix
$B=\left(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\right)\in\mathcal{B}_j^{\circ}$
and write $\delta=\det B=ac-b^2$. A \emph{completion} of $B$ is a ternary Gram
matrix $G$ with leading block $B$. It is determined by its last column
$(r_1,r_2,f)^{\mathsf{T}}$. We seek one pair $(x,y)$ such that, for every
maximal ternary lattice with a reduced Gram matrix $G$ completing $B$, some
integer $k$ makes $C_G(\lambda)$ positive definite and represented by $K_{j,p}$
at every prime, where $\lambda=(x,y,k)^{\mathsf{T}}$. By
Lemma~\ref{lem:functional}(a) such a pair rules out $B$ as the leading block of
any exception.

Take $\alpha=(x,y)^{\mathsf{T}}$ up to sign with $0\le x\le 6$, $|y|\le 6$ and
$\alpha\not\equiv 0\pmod{p}$ for every $p\ge 5$. Require
$\Delta=\delta-s(cx^2-2bxy+ay^2)>0$. For $p=2,3$ and each maximal Gram class
$\sigma_p=[G]_p$ with leading block $[B]_p$, we seek an arithmetic progression
for $k$ on which $K_{j,p}$ primitively represents $C_G(\lambda)$. For this
purpose we use the following sufficient \emph{local representation conditions},
at $2$ and $3$, respectively,
\begin{equation}
  \label{eq:block-23}
  [C_G(\lambda)]_2\in\mathcal{R}_{j,2},
  \qquad \lambda\bmod 3\in\mathcal{U}_{j,3}(\sigma_3).
\end{equation}
At $2$, the first inclusion asks whether three vectors of $K_{j,2}$ independent
modulo $2$ have Gram class $[C_G(\lambda)]_2$. For fixed $\sigma_2,x,y$ this
depends only on $k\bmod 4$. At $3$, we prescribe $k$ only modulo $3$, although
$[C_G(\lambda)]_3$ can depend on $k\bmod 9$. The second inclusion therefore
requires $[C_G(\lambda')]_3\in\mathcal{R}_{j,3}$ for every integral column
$\lambda'\equiv\lambda\pmod{3}$. By Lemma~\ref{lem:local-precision}, each
inclusion in \eqref{eq:block-23} gives the claimed primitive representation over
the corresponding $\Z_p$.

For each $\sigma_p$, take the least positive step of an arithmetic progression
all of whose terms satisfy the inclusion at $p$. Discard $\alpha$ if any
$\sigma_p$ admits no such progression. Otherwise the least steps divide $4$ at
$2$ and $3$ at $3$, so their maximum $m_p$ at each prime is a multiple of every
step there. By the Chinese remainder theorem, for each completion $G$ maximal at
both primes there is an arithmetic progression $k_0+m\Z$, with $m=m_2m_3$, on
which both inclusions in \eqref{eq:block-23} hold. Here $k_0$ may depend on $G$.

At $p\ge 5$ dividing $\Delta$, put $\nu_p=2$ if $p\mid\delta$ and
$B\not\equiv 0\pmod{p}$, and $\nu_p=1$ otherwise. Maximality gives
$G\not\equiv 0\pmod{p}$, so Lemma~\ref{lem:scalar-slice} shows that, for each
fixed $G$, the integers $k$ for which $C\bmod p$ has rank at most $1$ lie in at
most $\nu_p$ residue classes modulo $p$. Thus $L$ represents every maximal
ternary lattice with leading block
$B=\left(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\right)$ in a reduced basis
if a positive integer $g$ satisfies
\begin{equation}
  \label{eq:whole-block}
  \sum_{\substack{p\mid\Delta\\p\ge 5}}\nu_p\lceil g/p\rceil<g,
  \qquad sa(mg)^2<3\Delta.
\end{equation}
Indeed, $p\nmid m$, so each excluded class removes at most $\lceil g/p\rceil$ of
any $g$ consecutive terms. The first inequality therefore guarantees a $k$ among
these terms for which $C\bmod p$ has rank at least $2$ at every $p\ge 5$
dividing $\Delta$. At the other primes $p\ge 5$, $B'\bmod p$ is nonsingular.
Together with \eqref{eq:block-23}, Lemma~\ref{lem:functional}(b) and
Lemma~\ref{lem:local-precision} give representation by $K_{j,p}$ at every prime.
By \eqref{eq:lengths}, $D=\delta\gamma\ge 3\delta\beta/4=3\delta^2/(4a)$. Write
$D_0=\lceil3\delta^2/(4a)\rceil$. The second inequality in
\eqref{eq:whole-block} puts the upper bound \eqref{eq:sectionbound} strictly
below $D_0$. Thus no completion of $B$ in a reduced basis can be an exception.

\emph{The last-column test.} If the computation thus far has not certified
representation of every maximal completion of $B$ by one pair $(x,y)$, we group
its completions by the class $\rho=(r_1,r_2,f)\bmod 24$, using the reduced bases
and signs of Appendix~\ref{app:bounded}. We allow $(x,y)$ to depend on $\rho$
and bound $D=\det G$ for any exception in that class. A bound below $D_0$ rules
out the class. If the bound is at least $D_0$, the reduction inequalities leave
only finitely many integral last columns to~examine.

At $2$ the mixed entries $r_1,r_2$ modulo $4$ and $f$ modulo $8$ determine
$[G]_2$ together with $B$. At $3$ we fix all three entries modulo $3$ and
consider their lifts modulo $9$. Thus it suffices to distinguish $r_1,r_2$
modulo $12$ and $f$ modulo $24$. Maximality requires $4\nmid D$ and
$G\not\equiv 0\bmod 3$, both determined by $B$ and $\rho$. A class with no
maximal lift at $3$ contains no exception.

For a fixed $\rho$, we seek one pair $(x,y)$ and one arithmetic progression
$k_0+m\Z$ for all completions in that class. For every $k\in k_0+m\Z$ the first
inclusion in \eqref{eq:block-23} must hold for the single class $[G]_2$
determined by $B$ and $\rho$. The second must hold for every maximal class
$[G]_3$ with leading block $[B]_3$ and last column congruent to $\rho$ modulo
$3$. Thus the same pair and progression give local representations for every
integral last column in $\rho$ whose completion is maximal at $2$ and $3$. At
primes $p\ge 5$ the residue classes modulo $p$ excluded from the choice of $k$
may still depend on $G$. We try the integral pairs with $B'>0$ up to
simultaneous sign, since $C_G(-\lambda)=C_G(\lambda)$. For each pair, factor
$\Delta$ and omit primes $p\ge 5$ dividing $\Delta$ at which a diagonal entry of
$B'$ lies in $j(\F_p^\times)^2$, since then $C\bmod p$ represents $j$ for every
$k$. Discard the pair if both $B$ and $\alpha$ vanish modulo any remaining
prime. Take the least $g\ge 1$, if it exists, for which the sum in
\eqref{eq:whole-block} over just the remaining primes is less than $g$.
Equation~\eqref{eq:sectionbound} then bounds $D$ for every exception in this
class. For each class take the least bound obtained from these pairs and round
it down to an integer. Retain the class if this bound is at least~$D_0$. If any
class is retained, let $U(B)$ be the largest of the retained bounds. This
argument by last-column class applies directly to every block in
$\mathcal{B}_j$, whether or not one first seeks a single pair for the entire
block.

\emph{Enumeration and witnesses.} For each retained last-column class, we use a
program to enumerate the integral completions $G$ allowed by
$D_0\le\det G\le U(B)$ and the reduction conditions of
Appendix~\ref{app:bounded}. For each such $G$ that is maximal at $3$ and has
relatively prime entries, we may now choose the covector $\lambda$ separately.

\begin{certificate}[Coverage and representations]
  \label{cert:finite}
  Fix $L\in\{L_6,L_9\}$ with the decomposition given in~\eqref{eq:pairs}.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,nosep]
    \item
      For all but 836 blocks for $L_6$ and 5,147 for $L_9$ in
      $\mathcal{B}_j^{\circ}$, there is a recorded pair $(x,y)$ with integers
      $m,g\ge 1$ satisfying \eqref{eq:whole-block}. For each maximal completion
      $G$ of such a block there is a $k_0$ for which the local representation
      conditions~\eqref{eq:block-23} hold throughout $k_0+m\Z$. Hence every
      maximal ternary lattice with this leading block in a reduced basis embeds
      in $L$.
    \item
      For each block without a recorded pair in~\textup{(a)}, every last-column
      class $\rho$ compatible with maximality at $2$ and $3$ has a finite upper
      bound \eqref{eq:sectionbound} on the determinant of an exception in that
      class. Exactly 99 blocks for $L_6$ and 162 for $L_9$ have a class whose
      least bound is at least $D_0$. For each such block $B$, the certificate
      identifies those classes and their common upper bound $U(B)$.
    \item
      In the classes specified in~\textup{(b)}, exactly 10,905 Gram matrices for
      $L_6$ and 7,556 for $L_9$ satisfy $D_0\le D\le U(B)$, the reduced-basis
      inequalities and sign conventions of Appendix~\ref{app:bounded},
      maximality at $3$, and coprimality of the entries. For every such $G$, the
      recorded $\lambda$ gives a positive-definite $C_G(\lambda)$ represented by
      $K_{j,p}$ at every prime $p$.
  \end{enumerate}
\end{certificate}

For $L=L_9$, consider again $G=\operatorname{diag}(2,3,5)$ from
Section~\ref{sec:high}. Its leading block $B=\operatorname{diag}(2,3)$ passes to
the last-column test in part~(b), with $D_0=14$ and $U(B)=81$. This test rules
out an exception in the class of the original last column $(0,0,5)$ modulo~$24$.
The only completions of $B$ requiring individual witnesses in part~(c) have last
column $(1,1,f)$ with $f\in\{4,5,8,9,12,13\}$.

At $p=2,3$, part~(c) requires only an isometric embedding of $M=(\Z_p^3,C)$ into
$K_{j,p}$. When $[C]_p\notin\mathcal{R}_{j,p}$, the certificate specifies an
integral index-$p$ overlattice $M'$ of $M$ whose Gram matrix $F$ satisfies
$[F]_p\in\mathcal{R}_{j,p}$. Lemma~\ref{lem:local-precision} then gives a
primitive embedding of $M'$ into $K_{j,p}$; its restriction to $M$ gives the
required local embedding.

The bounds in Section~\ref{sec:high} and parts~(a) and~(b) of
Certificate~\ref{cert:finite} reduce the proof to the ternary Gram matrices $G$
enumerated in part~(c). For each such $G$, the recorded $\lambda$ gives a
positive-definite $C_G(\lambda)$ represented by $K_{j,p}$ at every prime, so
Lemma~\ref{lem:functional}(a) shows that $L$ represents $G$ over $\Z$. Thus
neither $L_6$ nor $L_9$ has an exception. Since every ternary lattice embeds in
a maximal integral overlattice (Section~\ref{sec:prelim}), both lattices are
$3$-universal, proving Theorem~\ref{thm:main}(i) and~(ii).

\section{The quinary counterexample}
\label{sec:five}

\begin{proposition}
  \label{prop:exception}
  The lattice $I_6\perp A_2$ does not represent the quinary lattice
  $\Lambda_{117}$ with Gram matrix
  \begin{equation}
    \label{eq:quinary}
    \begin{pmatrix}
       2 & -1 &  0 &  1 &  0 \\
      -1 &  2 & -1 &  0 &  1 \\
       0 & -1 &  2 &  0 &  0 \\
       1 &  0 &  0 &  6 & -1 \\
       0 &  1 &  0 & -1 &  7
    \end{pmatrix}.
  \end{equation}
\end{proposition}
\begin{proof}
  The leading principal minors are $2,3,4,21,117$, so $\Lambda_{117}$ is
  positive definite of determinant $117$. Suppose the basis in which
  \eqref{eq:quinary} is written maps to $w_1,w_2,w_3,w_4,w_5$ in $I_6\perp A_2$.
  For $1\le i\le 3$, the vector $w_i$ has norm~$2$. A nonzero $A_2$ component
  already has norm at least~$2$, so $w_i$ lies in one summand. The pairings
  $(w_1,w_2)=(w_2,w_3)=-1$ put all three vectors in the same summand. They are
  independent, so this summand is $I_6$. Each of these three vectors has exactly
  two nonzero coordinates, both $\pm1$. The support of $w_2$ meets each of the
  other two supports in one coordinate. Since $(w_1,w_3)=0$, the supports of
  $w_1$ and $w_3$ are disjoint or equal. Equal supports would give
  $w_1\equiv w_3\pmod{2}$, contrary to their pairings $1$ and $0$ with $w_4$.
  Thus after permuting the coordinate vectors $\varepsilon_i$ of $I_6$, the
  support of $w_i$ is $\{i,i+1\}$ for $1\le i\le 3$. Changing the signs of the
  coordinate vectors then gives $w_i=\varepsilon_i-\varepsilon_{i+1}$ for
  $1\le i\le 3$.

  Write $w_4=(u_0,u)$ and $w_5=(v_0,v)$ in $I_4\perp(I_2\perp A_2)$. The
  pairings with $w_i=\varepsilon_i-\varepsilon_{i+1}$ give
  \[
    u_0=(\xi+1,\xi,\xi,\xi),\qquad v_0=(\eta+1,\eta+1,\eta,\eta).
  \]
  The bounds $Q(u_0)\le 6$ and $Q(v_0)\le 7$ force $\xi,\eta\in\{-1,0\}$. Both
  values of $\eta$ give $Q(v)=5$. If $\xi=0$, then $Q(u)=5$ and
  $|(u,v)|=|-1-(u_0,v_0)|\in\{1,2\}$. If $\xi=-1$, then $Q(u)=3$ and
  $|(u,v)|\in\{0,3\}$.

  Now $2$ is the only positive norm below $6$ in $A_2$. Indeed, its norm form is
  $2(h^2-h\ell+\ell^2)$, and $h^2-h\ell+\ell^2\equiv(h+\ell)^2\pmod{3}$ excludes
  norm $4$. Since $3$ is not a sum of two squares, a norm-$5$ vector of
  $I_2\perp A_2$ lies in $I_2$, and a norm-$3$ vector projects to a vector of
  norm $1$ in $I_2$. In particular $v\in I_2$. Let $u'$ be the projection of $u$
  to $I_2$. Since $(u',v)=(u,v)$, the Gram determinant of $u',v$ equals
  $5Q(u')-(u,v)^2$. If $X$ is their coordinate matrix in the basis
  $\varepsilon_5,\varepsilon_6$, this determinant is
  $\det(X^{\mathsf{T}}X)=(\det X)^2$. For $\xi=0$ its possible values are
  $24,21$, and for $\xi=-1$ they are $5,-4$. None is an integer square.
\end{proof}

Proposition~\ref{prop:exception} proves Theorem~\ref{thm:main}(iii).

\section*{Use of generative AI}

I used LLMs to assist with computations, coding, and synthesis in the
preparation of this article, including GPT-6.2 Astra, GPT-5.* Pro, Claude Fable
5, Claude Opus 5.5, Claude Opus 4.*, and Gemini 3 Pro (all accessed in part via
Poe with the support of Quora, where I am an advisor). Additionally, I used
Refine.ink to review the draft for consistency, completeness, and clarity. The
choice of problem, the methods, and the final written form are my own. Any errors
remain my responsibility.

\appendix
\raggedbottom

\section{Finite verification}
\label{app:verification}

For each $L\in\{L_6,L_9\}$, our Python search computes the local representation
tables at $2$ and $3$ and uses them to bound the leading binary block $B$ of a
possible exception. For each $B\in\mathcal{B}_j^{\circ}$ it seeks one pair
$(x,y)$ that proves $L$ represents every maximal ternary lattice with leading
block $B$ in a reduced basis. For the remaining blocks it bounds $\det G$ in
each last-column class and enumerates the ternary Gram matrices $G$ still
requiring individual verification; for each such $G$ it tries covectors
$\lambda\in\{-2,-1,0,1,2\}^3$ until $C_G(\lambda)$ is positive definite and
represented by $K_{j,p}$ at every prime.

Table~\ref{tab:verification-commands} gives the commands to run from
\path{python/} in release~v4 of the accompanying
repository.\footnote{\url{https://github.com/scduko/Kim-Kim-Oh-Classification/tree/v4}.}
Both run on Python~3.10 or later and use only the standard library for exact
integer and rational arithmetic. The checker starts from the same primitive
representation tables and maximality tests as the search. It reconstructs the
local choices and determinant ranges, checks that the block and last-column
bounds cover every possible exception, and verifies a witness for each remaining
Gram matrix. Below, program paths are relative to \path{python/}. The five
certificate files are in its \path{certificates/} subdirectory.

\begin{table}[htbp]
  \centering
  \caption{Commands for reproducing the search and checking the certificates}
  \label{tab:verification-commands}
  \footnotesize
  \begin{tabular}{@{}ll@{}}
    Command & Reference transcript in \path{expected_output/} \\
    \hline
    \verb|python3 reproduce_ternary_search.py --workers 4|
      & \path{ternary_search.txt} \\
    \verb|python3 verify_ternary_certificates.py --workers 4|
      & \path{certificate_verification.txt}
  \end{tabular}
\end{table}

\subsection{Local representation tables}
\label{app:correction-tests}

The local tables identify which Gram classes admit a primitive representation by
$K_{j,p}$ at $p=2,3$. In the \path{verification/} directory,
\path{local_representation.py} constructs $\mathcal{R}_{j,p}$ and counts the
classes $[G]_p$ of maximal ternary $\Z_p$-lattices in
Table~\ref{tab:gram-classes}. The module \path{residue_census.py} then
determines the coefficient classes $\mathcal{U}_{j,p}([G]_p)$ used in
Section~\ref{sec:high}.

Fix $p\in\{2,3\}$ and let $J=\operatorname{diag}(d_1,\ldots,d_5)$ be the Gram
matrix of $K_{j,p}$ in Table~\ref{tab:local-targets}. Writing $z_i^{\mathsf{T}}$
for row $i$ of $X$ gives $X^{\mathsf{T}}JX=\sum_i d_i z_i z_i^{\mathsf{T}}$. To
construct $\mathcal{R}_{j,p}$, suppose the first $i-1$ rows contribute the
matrix $M$ to this sum and their reductions span $V\subseteq\F_p^3$. Appending
row $z^{\mathsf{T}}$ in position $i$ gives the update
\[
  ([M]_p,V)\longmapsto
  \bigl([M+d_i zz^{\mathsf{T}}]_p,\ V+\F_p(z \mathbin{\mathrm{mod}} p)\bigr).
\]
Start with $M=0$ and $V=\{0\}$. Enumerate $z$ modulo $4$ at $2$ and modulo $9$
at $3$ (modulo $3$ suffices if $3\mid d_i$). These residues determine both
entries on the right. After five rows, $[M]_p\in\mathcal{R}_{j,p}$ precisely
when the pair $([M]_p,\F_p^3)$ occurs. The maximal classes in
Table~\ref{tab:gram-classes} are determined by $4\nmid\det G$ at $2$ and
\eqref{eq:maximal} at $3$. The last two columns count primitively represented
classes among all Gram residues, including those of nonmaximal lattices.

\begin{table}[htbp]
  \centering
  \caption{Counts of ternary Gram matrix classes at $p=2,3$}
  \label{tab:gram-classes}
  \begin{tabular}{c|r|r|r|r}
    $p$ & All Gram residues & Classes of maximal lattices & $|\mathcal{R}_{3,p}|$ & $|\mathcal{R}_{9,p}|$ \\
    \hline
    $2$ & $32{,}768$ & $21{,}504$ & $28{,}420$ & $22{,}624$ \\
    $3$ & $531{,}441$ & $459{,}108$ & $451{,}386$ & $355{,}485$
  \end{tabular}
\end{table}

To construct $\mathcal{U}_{j,p}([G]_p)$, we test the lifts of each
$\bar\lambda\in\F_p^3$ for membership of $[C_G(\lambda)]_p$ in
$\mathcal{R}_{j,p}$. The class $[s\lambda\lambda^{\mathsf{T}}]_p$ depends only
on $\lambda\bmod 2$ for $(p,s)=(2,2)$, on $\lambda\bmod 4$ for $(2,1)$, and on
$\lambda\bmod 9$ at $3$.

\subsection{Arithmetic progressions and the uniform bound}
\label{app:prescriptions}

For each triple $(x,h,m)$ in Certificate~\ref{cert:progressions}, $h$ is the
common difference of the arithmetic progression $y_0+h\Z$. Once $y$ is chosen,
$m$ is the common difference of $k_0(y)+m\Z$. These common differences enter the
bound $H_j(a,t)$ that gives the determinant intervals in
Certificate~\ref{cert:ranges}; the module \path{verification/scalar_sieve.py}
computes these intervals. With \texttt{--verify-tables},
\path{audit/verify_steps_and_ranges.py} reconstructs the pairs $(h,m)$ and
checks the interval endpoints.

\emph{Local choices.} For fixed $\sigma$ and $x\bmod p$, list the pairs
$(y,k)\bmod p$ with $(x,y,k)^{\mathsf{T}}\bmod p\in\mathcal{U}_{j,p}(\sigma)$.
In the pair of local moduli $(h_p,m_p)$, a modulus of $1$ allows all residues
modulo $p$, and a modulus of $p$ selects one residue. The residue selected for
$k$ may depend on $y$. Thus $(1,1)$ is available if all pairs occur, $(1,p)$ if
every $y\bmod p$ admits some $k\bmod p$, $(p,1)$ if some $y\bmod p$ admits every
$k\bmod p$, and $(p,p)$ if at least one pair occurs. If one pair divides another
in both coordinates, keep the smaller pair, whose contribution to
\eqref{eq:scalar-cost} is no larger. When $x=0$, the signed-divisor condition
also holds for each divisor $h'$ of $h$, since every residue class modulo $h'$
contains a residue class modulo $h$. The 176 records in
\path{local_progression_steps.tsv} group maximal Gram matrix classes by $K_j$,
$p$, the retained lists for each $x\bmod p$, and the first diagonal entry
(modulo $8$ at $2$ or $9$ at $3$). The checker reconstructs each list and the
number of classes in each group.

For fixed $a$ take the groups whose first entries agree with $a$ modulo $4$ at
$2$ and modulo $3$ at $3$. For each $x$, the Chinese remainder theorem combines
a choice of $(h_2,m_2)$ and $(h_3,m_3)$ into the triple $(x,h_2h_3,m_2m_3)$. For
$x=0$ test every $y_0\bmod h$ and every $c_*\bmod\prod_{p\mid a,\ p\ge 5}p$ as
in Section~\ref{sec:high}.

For $2\le a\le 84$ the checker verifies that at least one triple remains for
each pair after imposing the restrictions on $x$. For $a\ge 73$ only $x>0$ is
used, and then $sx^2\le 72<a$. Hence the available triples depend only on
$a\bmod 12$, so the checks for $73\le a\le 84$ complete
Certificate~\ref{cert:progressions}.

\emph{The gap bound.} For $0\le t<27$, let $g_t$ be the least $g\ge 1$
satisfying $\sum_{i=1}^t\lceil g/q_i\rceil<g$. In either arithmetic progression
$y_0+h\Z$ or $k_0(y)+m\Z$ of Section~\ref{sec:high}, a forbidden class modulo
$p\ge 5$ excludes at most $\lceil g/p\rceil$ of any $g$ consecutive terms, since
$p$ divides neither step. The sum bounds all exclusions, since the $i$-th
smallest prime used is at least $q_i$. Such a $g$ exists since
$\sum_{i=1}^{26}1/q_i<1$.

For $t\ge 27$, index the terms of either arithmetic progression by consecutive
integers. Its step is coprime to the chosen primes, so each forbidden class
excludes one class of indices. For any subset of these primes, the Chinese
remainder theorem gives one class of indices modulo their product satisfying all
the forbidden congruences in that subset. Its count among $g$ consecutive
indices differs from $g$ divided by that product by less than $1$.
Inclusion--exclusion therefore counts the surviving indices with error less than
$2^t$ from $g$ times their density. This density is at least
$\prod_{i=1}^t(1-1/q_i)\ge 4/(t+4)$, since $q_i\ge i+4$. Thus $g_t=(t+4)2^{t-2}$
guarantees a surviving index.

In this range $w\le 6g_t$ and $(1-sx^2/a)^{-1}\le 73$, since $sx^2<a$ and
$sx^2\le 72$. Hence \eqref{eq:scalar-cost} has right-hand side at most
$2\cdot73(36/4+36/3)g_t^2=3066g_t^2$. At $t=27$ direct integer comparison gives
$3P_t>4(3066g_t^2)^2$. As $t$ increases, $\sqrt{P_t}$ grows by $\sqrt{q_{t+1}}$,
while $g_t^2$ grows by $4((t+5)/(t+4))^2$. The former factor exceeds the latter
at $t=27$ and the inequality persists by monotonicity. This rules out
$\sqrt{3P_t/4}\le H_j(a,t)$ for all $t\ge 27$.

\emph{Determinant ranges.} For $t<27$ evaluate $H_j(a,t)$ in rational
arithmetic. Test $2\le a\le 72$ individually. For $a\ge 73$ choose
$a_0\in[73,84]$ with $a_0\equiv a\pmod{12}$. The same triples are available for
$a$ and $a_0$, though their bounds in \eqref{eq:scalar-cost} use the actual
first entry. For each triple the bound decreases as $a$ increases. Thus
$H_j(a,t)\le H_j(a_0,t)$. If $3P_t>4H_j(a_0,t)^2$, discard the class. Otherwise
$3a/4\le\beta\le H_j(a,t)$ gives $a\le 4H_j(a_0,t)/3$. Within these limits the
checker computes the integer endpoints in Certificate~\ref{cert:ranges} and
compares them with the intervals used to enumerate the blocks.

\subsection{Enumeration of bounded matrices}
\label{app:bounded}

Certificate~\ref{cert:finite} reduces the candidate binary blocks to a finite
list of ternary Gram matrices and gives a representation for each. The programs
\path{audit/verify_block_coverage.py} and
\path{audit/verify_representation_witnesses.py} verify the completeness of this
list and the representations, respectively.

The checker enumerates the blocks of $\mathcal{B}_j(a,t)$
(Section~\ref{sec:finite}) in $(b,c)$ order for each pair $(a,t)$ of
Certificate~\ref{cert:ranges}. For each $b$ it takes the integers $c\ge a$ for
which $ac-b^2$ lies in the corresponding determinant interval. It retains $B$ in
$\mathcal{B}_j^{\circ}$ when $H_j(B,t)$ is defined and $ac-b^2\le aH_j(B,t)$.

\emph{Pairs recorded for entire blocks.} The file
\path{binary_block_pairs.json.gz} either gives one pair $(x,y)$ for $B$ or
records that $D$ must be bounded separately for each last-column class. To check
a recorded pair at $p$, range over the classes $\sigma=[G]_p$ of maximal
$\Z_p$-lattices with leading block $[B]_p$. At $2$, keep the $k\bmod 4$ for
which $[C]_2\in\mathcal{R}_{j,2}$. At $3$, keep the $k\bmod 3$ with
$(x,y,k)^{\mathsf{T}}\bmod 3\in\mathcal{U}_{j,3}(\sigma)$. An empty set rules
out the pair. Otherwise the least step is $1$ for the full set, $2$ at $p=2$ if
the proper set contains an entire parity class, and the modulus ($4$ or $3$) in
the other cases. Take the largest step over these matrix classes at each prime.
With their product $m$ the checker verifies \eqref{eq:whole-block} for the
recorded pair. The search uses the following sufficient estimate for the sum in
\eqref{eq:whole-block}.

\begin{lemma}
  \label{lem:window}
  Let $d$ be the product of the primes from $5$ through $47$ dividing
  $\Delta>0$. Let $\ell,\ell_2$ be the largest nonnegative integers with
  $53^\ell\le\Delta/d$ and $53^{\ell_2}\le\gcd(\Delta,\delta)$, respectively.
  The first inequality in \eqref{eq:whole-block} holds if
  \[
    \sum_{p\mid d}\nu_p\lceil g/p\rceil
          +(\ell+\ell_2)\lceil g/53\rceil<g.
  \]
  If $d<35$ and $\gcd(\Delta,\delta)<5$, take $g=1+\ell$ for $d=1$ or $g=2+\ell$
  for $d>1$, provided $g\le 5$.
\end{lemma}
\begin{proof}
  The distinct primes $p\ge 53$ dividing $\Delta$ have product dividing
  $\Delta/d$, so there are at most $\ell$. Those with weight $2$ also divide
  $\gcd(\Delta,\delta)$, so at most $\ell_2$ contribute twice. In the last case
  all weights are $1$, at most one prime divides $d$, and $\lceil g/p\rceil=1$
  for every $p\ge 5$.
\end{proof}

\emph{Last-column classes.} For each remaining block take
$\rho=(r_1,r_2,f)\bmod 24$ with $4\nmid D$ and $G\not\equiv 0\bmod 3$. For each
$\rho$ try the pairs $(x,y)$ with $B'>0$ up to simultaneous sign. They lie in
the finite box $sx^2<a$, $sy^2<c$. At $2$, the block and $\rho$ determine
$[G]_2$. Keep each $k$ modulo $2$ if $s=2$, or modulo $4$ if $s=1$, for which
$[C_G((x,y,k)^{\mathsf{T}})]_2\in\mathcal{R}_{j,2}$. At $3$, consider the
classes $\sigma=[G]_3$ of maximal $\Z_3$-lattices with leading block $B\bmod 9$
and last column congruent to $\rho\bmod 3$. Keep $k\bmod 3$ if
$(x,y,k)^{\mathsf{T}}\bmod 3\in\mathcal{U}_{j,3}(\sigma)$ for every such
$\sigma$. If there is no such $\sigma$, then $\rho$ has no maximal lift at $3$.
The Python checker includes these $\rho$ in its initial count and verifies that
none contributes a matrix to the enumeration. For nonempty sets at both primes,
the least permissible local steps have product $m$. The checker reconstructs the
surviving classes and $U(B)$ by Section~\ref{sec:finite} and compares them with
\path{last_column_bounds.json.gz}. The record uses one bit per
$(r_1\bmod 12,r_2\bmod 12,f\bmod 24)$, so four nominal classes modulo $24$ share
each bit.

\emph{Integral lifts.} Write $R_B(r)=cr_1^2-2br_1r_2+ar_2^2$, so
$D=\delta f-R_B(r)$. Combining $D_0\le D\le U(B)$ with the bounds on the reduced
Gram entries from Section~\ref{finite:geometry} gives
\[
  \begin{gathered}
    0\le 2r_1\le a,\qquad 2|ar_2-br_1|\le\delta,\\
    \max\!\left(a,\left\lceil\frac{\delta+r_1^2}{a}\right\rceil,
                   \left\lceil\frac{D_0+R_B(r)}{\delta}\right\rceil\right)
    \le f\le\left\lfloor\frac{U(B)+R_B(r)}{\delta}\right\rfloor.
  \end{gathered}
\]
The enumeration uses two further choices of signs. If $r_1=0$, negating $e_3$ if
necessary gives $r_2\ge 0$. If $b=0$ or $2b=a$, we may also take
$ar_2-br_1\ge 0$. Indeed, replacing $e_2$ by $-e_2$ or $e_1-e_2$, respectively,
preserves $B$ and $r_1$ and negates $ar_2-br_1$. Both substitutions preserve the
reduction bounds, and when $r_1=0$ the two sign conditions agree. The fourth row
of Table~\ref{tab:enumeration} counts the lifts satisfying these bounds and sign
conditions. The last row counts those that are maximal at $3$ and have
relatively prime entries. Maximality excludes an odd prime dividing all entries,
and all entries even would give $8\mid D$. These necessary conditions can
include Gram matrices in nonreduced bases and lattices nonmaximal at larger
primes. The checker compares the list of Gram matrices entry by entry with
\path{bounded_gram_matrices.txt.gz}.

\begin{table}[htbp]
  \centering
  \caption{Counts of binary blocks and ternary completions for $L_6$ and $L_9$}
  \label{tab:enumeration}
  \begin{tabular}{l|r|r}
    & $L_6$ & $L_9$ \\
    \hline
    Binary blocks in $\mathcal{B}_j^{\circ}$ of Section~\ref{sec:finite} & $534{,}827$ & $8{,}521{,}181$ \\
    Blocks with $D$ bounded by last-column class & $836$ & $5{,}147$ \\
    Blocks with a last-column class of bound $\ge D_0$ & $99$ & $162$ \\
    Bounded integral lifts in the surviving classes & $29{,}831$ & $10{,}407$ \\
    Gram matrices tested & $10{,}905$ & $7{,}556$
  \end{tabular}
\end{table}

\emph{Checking the representations.} For each $G$,
\path{representation_witnesses.jsonl.gz} gives $\lambda$ and two $5\times3$
matrices $X_2,X_3$. Check positivity of the leading principal minors of
$C=C_G(\lambda)$. At $p=2,3$, take $F=C$ unless the record gives a column $z$
defining an index-$p$ overlattice. Its first nonzero entry is $1$. Replace the
corresponding basis vector by $z/p$ and check that the resulting Gram matrix $F$
has entries in $\Z_p$. For $J$ as in Table~\ref{tab:local-targets}, verify
$[X_p^{\mathsf{T}}JX_p]_p=[F]_p$ and $\operatorname{rank}(X_p\bmod p)=3$.
Lemma~\ref{lem:local-precision} gives an exact local embedding, which in the
overlattice case restricts to the lattice with Gram matrix $C$.

At each $p\ge 5$ dividing the gcd of the $2\times2$ minors of $C$, check that a
diagonal entry modulo $p$ lies in $j(\F_p^\times)^2$. At all other $p\ge 5$ the
rank is at least $2$, so Lemma~\ref{lem:functional}(b) gives local
representation in both cases. All recorded $\lambda$ for $L_6$ lie in
$\{-1,0,1\}^3$. For $L_9$ the search first succeeds outside this box for 56
matrices, each with $\max(|x|,|y|,|k|)=2$.

\section{Formal verification in Lean}
\label{app:lean}

We have formalized the argument, including the certificate verification, in
Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib}. The declaration
\texttt{KimKimOh.mainTheorem} proves the three assertions of
Theorem~\ref{thm:main} without hypotheses. Within the repository's \path{lean/}
directory, \path{KimKimOh/Statement.lean} gives the statement and
\path{KimKimOh/Main.lean} assembles its proof. The counts of isometry classes
following Theorem~\ref{thm:main} combine these three assertions with the
candidate lists in Theorem~\ref{thm:kko}.

For the norm-$1$ reduction, the formalization proves the $2$-universality of
$\langle 1,1,2\rangle\perp A_2$ and $\langle 1,1,3\rangle\perp A_2$. For
Lemma~\ref{lem:functional}(a), it uses Jonathan Hanke's \texttt{QuadFormsKB}
\cite{HankeQuadFormsKB} to show that if $K_j$ represents $C$ locally everywhere,
then some lattice in its genus represents $C$ over $\Z$. The mass formula from
the same library, together with the orders of the automorphism groups, gives
class number $1$ for both $K_3$ and $K_9$. In Lean, local representation at $p$
means solvability of the Gram matrix equation modulo $p^e$ for every $e\ge 1$.
Compactness gives the equivalent formulation over $\Z_p$. For the quinary case,
\path{KimKimOh/Quinary.lean} proves that the lattice of determinant $117$ in
Proposition~\ref{prop:exception} does not embed in $I_6\perp A_2$.

Lean evaluates the finite tests on the certificate data in its kernel
(\texttt{decide +kernel}). For Certificate~\ref{cert:progressions}, it checks
witnesses for the local representation tables at $2$ and $3$ and the residue
choices giving the steps $h,m$. For Certificate~\ref{cert:ranges}, it verifies
that the lists of pairs $(a,t)$ cover every possible exception. For
Certificate~\ref{cert:finite}, it verifies that every block in
$\mathcal{B}_j^{\circ}$ either satisfies the whole-block inequality or occurs on
the list for the last-column test. For each listed block it checks the bounds
and enumerates the remaining integral lifts. The proof requires these lists to
cover every remaining case. The enumeration in Appendix~\ref{app:bounded} gives
the exact counts in Table~\ref{tab:enumeration}.

For each remaining $G$, both verifications use the recorded $\lambda$ and check
positive definiteness of $C_G(\lambda)$ and local representation at every prime.
At $2$ and $3$ the Python checker verifies the supplied matrices $X_p$ directly.
Lean checks the Gram class of $C_G(\lambda)$, or of its specified index-$p$
overlattice, against its verified local table.

To build the proof with the pinned Lean~4.36.0 toolchain, run
\texttt{lake exe cache get} and then \texttt{lake build} from \path{lean/}. The
axiom audit (\texttt{lake env lean scripts/CheckAxiomsMain.lean}) follows the
dependencies of the main theorem, including the proofs imported from
\texttt{QuadFormsKB}, and finds only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. For the Lean declarations corresponding to each step,
see \path{docs/PAPER_CORRESPONDENCE.md}. The verification record in
\path{docs/STATUS.md} reports the full build, the axiom audits, and a second
kernel check of all project modules, one module at a time.

\end{document}